\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage[hmargin=25mm,vmargin=20mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\N}{\mathbb N}

\newcommand{\F}{\mathcal F}
\newcommand{\el}{\ell^\infty}

\newcommand{\dist}{\operatorname{dist}}

\newcommand{\eps}{\varepsilon}

\newcommand{\A}{\mathcal A}
\newcommand{\U}{\mathcal U}
\newcommand{\pp}{\mathfrak p}
\newcommand{\cc}{\mathfrak c}
\newcommand{\row}{\mathrm{row}}
\newcommand{\one}{\mathbf 1}
\newcommand{\Cant}{2^{\N}}
\newcommand{\cl}[1]{\overline{#1}}
\title{A Calder\'on--Mityagin couple without a uniform bound}
\author{An Ju}
\date{January 4, 2027}
\begin{document}
\maketitle
\begin{abstract}
We construct in ZFC a nested real Banach couple for which every
$K$-dominated pair admits a bounded linear transport, but no common
bound works. The second endpoint is a separable Hilbert space. Even
one fixed output requires arbitrarily large operator norms from
inputs with exactly its $K$-functional. The regularized couple, in
contrast, has a uniform bound of two. We use an almost disjoint
family to obstruct diagonal extension, then a simultaneous push-out
to allow transports on small input sets without removing that
obstruction. A choice of Hilbert row functionals reduces the
extension problem for each input to at most one costly column.
\end{abstract}

\section{The question and the example}
For a real Banach couple $A=(A_0,A_1)$ let
\[
 K_A(t,x)=\inf_{x=x_0+x_1}(\|x_0\|_{A_0}+t\|x_1\|_{A_1}),\qquad
 x\in A_0+A_1,\quad t>0 .
\]
Write $y\preceq_A x$ if $K_A(t,y)\le K_A(t,x)$ for all $t>0$.
A couple operator is linear on the sum and bounded on both
endpoints, with norm the maximum of the endpoint norms.
The Calder\'on--Mityagin (CM) property says that whenever
$y\preceq_A x$, some such operator sends $x$ to $y$.
It is \emph{uniform} if one finite norm bound suffices for all
these choices. By rescaling $y$, these are the operator definitions
of \cite[Definition 2.4]{ACN}, with no regularity imposed.

Kalton \cite[p.~234]{K} noted the absence of known nonuniform
examples at the time. Astashkin, Cwikel and Nilsson
\cite[Section 7, p.~40]{ACN} ask whether the CM property implies
its uniform version. The answer in this generality is negative.

\begin{theorem}\label{thm:main}
There is a real Banach couple $A$ with $A_1$ a separable Hilbert
space contractively included in $A_0$, having the following properties.
\begin{enumerate}
\item $A$ is CM. There exist $x^{(m)}\in A_0$, $m=0,1,\ldots$,
with identical $K_A$-functionals and
\[
 \min\{\|T\|:T\text{ a couple operator},\ T x^{(m)}=x^{(0)}\}=m+1 .
\]
\item $R=\cl{A_1}^{\,A_0}$ is separable, and $(R,A_1)$ is uniformly
CM with bound $2$. All the $x^{(m)}$ belong to $R$.
\item $A_0$ is nonseparable and $R\ne A_0$.
\end{enumerate}
\end{theorem}

The difference is the price of extending operators beyond $R$.
The conditional construction in \cite{UO} addressed this price
using a hypothesis about measures on the continuum. Here we work
in ZFC throughout. We change the \emph{range} available to an
extended scalar read: it need only take values in a larger space
$Y$, not in $c_0$. This is why the argument need not give a
counterexample with a prescribed scalar target. We make that
distinction explicit at the end.

Use $\N=\{1,2,\ldots\}$, $M=\{0,1,\ldots\}$,
$c_0=c_0(\N)$, $\el=\ell^\infty(\N)$, and write $e_n$ for a
coordinate vector. For $B\subset\N$, $P_B$ is coordinate
restriction followed by zero extension. A bounded $V:c_0\to\el$
has rows in $\ell^1$ of norm at most $\|V\|$; write $V^\row$
for their action on $\el$, not a map to the full bidual of $\el$.
The proof has three ingredients: a tree construction for finite
lists of matrices, a diagonal obstruction stable under many
simultaneous extensions, and a couple in which each individual
profile can still be read.

\section{Simultaneous witnesses on a tree}
Enumerate the finite binary strings by the squares
$E=\{k^2:k\in\N\}$ in order of length, writing $e(t)$ for the
index of $t$. Put $L_\alpha=\{e(\alpha|j):j\ge0\}$ for
$\alpha\in\Cant$, and
\[
 \mathcal P(S)=\{\alpha: S\cap L_\alpha\text{ is infinite}\}.
\]
The sets $S$ for which $\mathcal P(S)$ is countable form a proper
ideal, since $\mathcal P$ preserves finite unions. Choose an
ultrafilter $\pp$ extending its dual filter. It is free, contains
$E$, and $\mathcal P(S)$ is uncountable whenever $S\in\pp$.
Call sets outside $\pp$ small.

\begin{lemma}\label{lem:tree}
There is a family $\A$ of infinite sets, each on a distinct branch
(i.e., contained in its $L_\alpha$), with the following property.
Given $S\in\pp$ and a finite list of contractions $V_i:c_0\to c_0$
with $V_iP_S=0$, there are an uncountable $\U\subset\A$ consisting
of subsets of $S$ and a countable $\Gamma\subset\A$ such that
\begin{equation*}\tag{W}\label{eq:W}
 \lim_{\substack{n\to\infty\\n\in A}}
 (V_i^\row\one_C)_n=0
 \qquad (A\in\U,\ C\in\A\setminus\Gamma,\ \text{all }i).
\end{equation*}
In particular distinct members of $\A$ have finite intersection.
\end{lemma}

\begin{proof}
\emph{One configuration.}
Fix $S,V_1,\ldots,V_d$ and, for $n\in S\cap E$, define
\[
 v_n(t)=\sum_{i=1}^d\sum_{u\succeq t}|(V_i e_{e(u)})_n|,
\]
where $\succeq$ denotes extension, including equality. The sum of
$v_n(t)$ over any finite antichain is at most $d$, and
$v_n(t)\ge v_n(t0)+v_n(t1)$.

First choose candidates $A_x\subset S\cap L_{\alpha_x}$ for
$x\in\Cant$, with distinct $\alpha_x$, so that along $A_x$
each $v_n(t)$ tends to a limit $v_x(t)$ continuous in $x$.
Here are details. Start with $D=S\cap E$. At each construction node
of depth $k$ (starting at one) we have eligible square indices $D$
in one prefix cone with $\mathcal P(D)$ uncountable.
Partition $D$ into finitely many classes by putting the first
$k$ cylinder values in bins of width at most $2^{-k}$ in a fixed
enumeration. Retain a class $D'$ with $\mathcal P(D')$ uncountable.
Choose $n=e(t)\in D'$ above the earlier selections with
uncountably many branches of $\mathcal P(D')$ through $t$; the
eligible cones cover $\mathcal P(D')$ countably. These branches
split into two incomparable subcones each containing uncountably
many of them. Otherwise the unique uncountable cone at every
successive length would leave just one branch and countably
many countable remainders. Pass to $D'$ in each of the two cones,
discarding indices up to $n$. Each child retains the required
uncountability. Along a path the chosen indices form $A_x$;
nested prefixes determine $\alpha_x$. The common bins for all
descendants give both convergence and continuity. The antichain
and child inequalities pass to the limits.

\emph{Removing shared exceptional branches.}
For a branch $\beta$ let $a_\beta(x)=\inf_j v_x(\beta|j)$.
For fixed $x$, at most $kd$ branches have $a_\beta(x)\ge1/k$:
separate any finite selection at a common length. Also
\[
 H_k=\{(x,\beta):a_\beta(x)\ge1/k\}
\]
is closed, by the formula using prefixes. Let $G$ consist of
branches for which $\{x:a_\beta(x)\ge1/k\}$ has interior for
some $k\ge1$. This set of branches is countable by testing a
countable dense set of parameters. Each $a_\beta$ is upper
semicontinuous. There is a dense $G_\delta$ of points of ambient
continuity for all $a_\beta$, $\beta\in G$: on any open set
choose a point within $\eps$ of the infimum and then a smaller
open set on which the oscillation is at most $2\eps$; apply Baire.

We construct a Cantor subset $P$ of the parameter space on which
no two distinct points share a positive mass branch outside $G$.
At step $k$ split each retained parameter cone into two disjoint
smaller clopen cones of diameter at most $2^{-k}$. Choose one
point $x_i$ of the dense $G_\delta$ in each new cone, successively
avoiding any common mass at least $1/k$ outside $G$ with a
previous choice. Only finitely many closed nowhere dense sets
need be avoided at each choice.

The cones can be shrunk around these points to enforce the same
avoidance for \emph{every} pair of points in different new cones.
Indeed, failure for a pair gives sequences $x'_j\to x_i$,
$x''_j\to x_l$ and shared branches $\beta_j\notin G$ with masses
at least $1/k$ at both points. Pass to a subsequence with
$\beta_j\to\beta$. Closedness of $H_k$ forces $\beta\in G$ by
the choice of the two centers. For each prefix $t$ of $\beta$,
eventually $\beta_j$ and $\beta$ both extend $t$ and are distinct.
Iterating the child inequality up to their split gives
\[
 v_{x'_j}(t)\ge a_\beta(x'_j)+1/k .
\]
Continuity at $x_i$ and then the infimum over $t$ give
$a_\beta(x_i)\ge a_\beta(x_i)+1/k$, impossible. There are only
finitely many pairs at this step. Iterating gives $P$, since
distinct paths are separated at all sufficiently late stages.

Thus the countable sets $F_x=\{\beta\notin G:a_\beta(x)>0\}$,
$x\in P$, are pairwise disjoint. For $C\subset L_\beta$ with
$\beta\notin G\cup F_x$, the limit in \eqref{eq:W} along $A_x$
is zero. Indeed, the finitely many terms before length $j$ give
a null sequence since each $V_i$ takes values in $c_0$. The
remaining absolute contribution has limsup at most
$v_x(\beta|j)$. Take the infimum. For $C=A_x$ the result holds
regardless of exceptions since $A_x\subset S$ and the matrix
columns on $S$ vanish.

\emph{Simultaneous choice.}
There are at most $\cc=2^{\aleph_0}$ configurations since the
operators are countable matrices. Prepare the candidates, $G$ and
$P$ once per configuration. List each configuration $\cc$ times
in a list indexed by the initial ordinal of $\cc$. At each stage
choose $x\in P$ for that configuration with $\alpha_x$ neither
used nor forbidden, and $F_x$ disjoint from all previously used
branches. Earlier stages have used or forbidden fewer than $\cc$
branches: even for singular $\cc$, the cardinality of the stage
times $\aleph_0$ is less than $\cc$. Distinctness of $\alpha_x$
and disjointness of $F_x$ exclude fewer than $\cc$ candidates.
Add $A_x$ to $\A$, mark $\alpha_x$ used and forbid $F_x$ for
future choices. For a configuration use its selected sets as
$\U$ and the members of $\A$ on branches in its fixed $G$ as
$\Gamma$. The only possible selected member on a branch of
$F_x$ is $A_x$ itself, already handled. This proves \eqref{eq:W}.
\end{proof}

\section{Amalgamation and a diagonal obstruction}
Let $X$ be the closed span in $\el$ of $c_0$ and the vectors
$\one_A$, $A\in\A$, and let $j:c_0\to X$ be inclusion.
Then $X/j(c_0)$ is isometric to $c_0(\A)$, with
$[\one_A]\leftrightarrow e_A$. For a finite combination, its
distance to $c_0$ is the limsup of its absolute coordinates,
equal by almost disjointness to the largest absolute coefficient.
Pass to the closure. In particular $X$ is nonseparable.
For the operator theory of spaces built from almost disjoint
families see \cite{KL}. We need the specific simultaneous
vanishing in Lemma~\ref{lem:tree}, not a classification of
operators on $X$.

\subsection{The push-out}
For a closed subspace $U$ of a Banach space $D$ let $\mathcal V(U)$
consist of all contractions $V:c_0\to U$ such that $V=VP_B$ for
some small $B$. The restriction concerns \emph{input} coordinates.
Use the simultaneous push-out (compare \cite[Sections 2--3]{PO})
\begin{equation}\label{eq:po}
 Z(D,U)=
 \frac{D\oplus_1\big(\bigoplus_{V\in\mathcal V(U)} X\big)_1}
 {\{(-\sum_V Vh_V,(jh_V)_V):(h_V)_V\in(\bigoplus_V c_0)_1\}} .
\end{equation}
The denominator is closed by its second coordinate, and $D$
embeds isometrically since $\|\sum Vh_V\|\le\sum\|h_V\|$.
Write $i_V:X\to Z(D,U)$ for the contractive label map.
It satisfies $i_V jh=Vh$ and need not be injective. In particular
the zero label need not act as zero on $X$. Modulo $D$ the
space is isometrically $(\bigoplus_V c_0(\A))_1$: dividing
out $D$ first leaves the coordinate quotients, with the sum
of distances as quotient norm (approximate the infima with
summable errors on the countable support).

\begin{lemma}\label{lem:relabel}
Suppose $B:D\to Z(D',U')$ is bounded and $B|_U=H:U\to U'$.
For $\lambda>0$ with $\lambda\ge\|H\|$, $B$ extends to
$Z(D,U)\to Z(D',U')$ with norm at most $\max(\|B\|,\lambda)$.
\end{lemma}
\begin{proof}
On copy $V$ take $\lambda i_{HV/\lambda}$. The new contraction
has the same allowed input support. These maps and $B$ kill
the relations together, and the $\ell^1$ sum gives the bound
even for coinciding new labels.
\end{proof}

Put $Y=Z(c_0,c_0)$ and let $Q:Y\to(\bigoplus_V c_0(\A))_1$
be its quotient by the base $c_0$. There is a contraction
$\rho:Y\to\el$ equal to the identity on the base and satisfying
$\rho i_V=V^\row|_X$ on the labels: these prescriptions agree
on the relations. We make no assumption that $\rho$ takes
values in $c_0$.

\subsection{Two estimates}
\begin{lemma}\label{lem:tight}
For every bounded $U:X\to(\bigoplus_{i\in I} Z_i)_1$ and
$\eps>0$ there is a finite set of labels outside which the
tail of $U$ has operator norm less than $\eps$.
\end{lemma}
\begin{proof}
Embed $X^*$ in $\ell^1(\N)\oplus_1\ell^1(\A)$ by taking
the restriction to $c_0$, then the residual after subtracting
the corresponding row functional on $X$. The residual is a
functional on $X/c_0$. The resulting linear map $J$ satisfies
$\|\varphi\|\le\|J\varphi\|_1\le3\|\varphi\|$.
If the conclusion fails, successively select disjoint finite
label blocks, unit inputs and norm-one functionals on the
blocks so the pullbacks $\varphi_k$ have norms at least
$\eps/2$. This is possible by approximating a tail norm on
one input and then truncating its image. Every signed sum
of the first $N$ pullbacks has norm at most $\|U\|$.
But for independent uniform signs $\sigma_k$,
\[
 3\|U\|\ \ge\ \mathbb E\Big\|\sum_{k=1}^N\sigma_k J\varphi_k\Big\|_1
 \ \ge\ \frac1{\sqrt3}
  \Big(\sum_{k=1}^N\|J\varphi_k\|_1^2\Big)^{1/2}.
\]
Indeed for a scalar sign sum $S$ expansion gives
$\mathbb E S^4\le3(\mathbb E S^2)^2$ and H\"older gives
$\mathbb E S^2\le(\mathbb E |S|)^{2/3}(\mathbb E S^4)^{1/3}$.
Apply this coordinatewise and use the Euclidean triangle
inequality on the vectors of absolute coefficients. Let $N$
grow to obtain a contradiction.
\end{proof}

\begin{lemma}[Rosenthal matrix paving]\label{lem:pave}
For bounded $D:c_0\to\el$ and $\eta>0$, there is a finite
coloring of $\N$ such that
$\sum_{i\ne n,\ \mathrm{color}(i)=\mathrm{color}(n)}|D_{ni}|\le\eta$
for every $n$.
\end{lemma}
\begin{proof}
See \cite[Theorems 18--19 and discussion]{KM} for this paving
principle and its antecedents. We give the argument for clarity.
Assume $b=\|D\|>0$. In a finite square truncation put
$w_{ni}=|D_{ni}|$ off the diagonal and zero on it.
The vector $u=\sum_{k\ge0}(w^\top/(2b))^k\one$ converges in
finite-dimensional $\ell^1$, is strictly positive, and satisfies
$w^\top u\le2bu$. For an integer $q>3b/\eta$ minimize the
total weight of monochromatic unordered pairs over $q$-colorings,
using weights $u_nw_{ni}+u_iw_{in}$. At each vertex the cost
within its own color is no greater than the average over colors,
by recoloring. That average is at most $3bu_n/q$. Retain just
the outgoing part and divide by $u_n$. Pass to a pointwise
convergent subsequence of colorings of growing initial squares,
extending them arbitrarily. Every finite partial row sum has
the desired bound, hence so does the full sum.
\end{proof}

\subsection{What extensions cannot do}
\begin{proposition}\label{prop:pz}
For every bounded $T:X\to Y$,
\begin{equation*}\tag{PZ}\label{eq:pz}
 \lim_{n\to\pp}(\rho T j e_n)_n=0 .
\end{equation*}
There is no assumption on where $T$ sends $j(c_0)$ in $Y$.
\end{proposition}
\begin{proof}
Otherwise for $D=\rho Tj$ we have $|D_{nn}|>\delta>0$
on a set in $\pp$. Pave $D$ at $\eta=\delta/8$ and intersect
this set with the color class in $\pp$. By Lemma~\ref{lem:tight}
retain finitely many labels $V_1,\ldots,V_d$ for $QT$,
leaving tail norm less than $\delta/8$. Remove from the
intersection a small input support for each retained label.
The resulting $S$ is still in $\pp$, so Lemma~\ref{lem:tree}
gives $\U,\Gamma$.

For all but countably many $A\in\A$ we have
$\rho T\one_A=D^\row\one_A$. Indeed the difference in each
output row annihilates $j(c_0)$ and thus corresponds to a
member of $\ell^1(\A)$, supported on a countable set. Delete
the union of these exceptions from $\U$.
For distinct $A,C\in\U$ put $z=\one_A-\one_C$, of norm one.
On $A\setminus C$ we have $|(\rho Tz)_n|\ge7\delta/8$ by
paving, since both sets lie in $S$. Thus
\[
 \|[(\rho Tz)|_A]\|_{\ell^\infty(A)/c_0(A)}\ge7\delta/8 .
\]
The map $y\mapsto[(\rho y)|_A]$ is a contraction killing the
base, so factors contractively through $Q$. In each retained
label the factor kills every $e_L$ with $L\notin\Gamma$ by
\eqref{eq:W}, hence kills the whole part outside $\Gamma$
by density. Write $\Pi$ for projection onto the retained
labels restricted to $\Gamma$. Subtracting the tail gives
$\|\Pi QTz\|\ge3\delta/4$. Thus $\Pi QT\one_A$, $A\in\U$,
form an uncountable uniformly separated set in a finite sum
of copies of the separable space $c_0(\Gamma)$, impossible.
\end{proof}

\section{A scalar transport on the regular part}
Let $w_i=4^i$, $H=\{u:\|u\|_H^2=\sum_i w_i|u_i|^2<\infty\}$,
and $\F=(c_0,H)$. We give a self-contained bound, in the spirit
of weighted $L^p$ interpolation \cite{Sp}. The constant here is
not an optimization problem.

\begin{lemma}\label{lem:transport}
For $u,v\in c_0$ with $v\preceq_{\F}u$ there is a couple operator
on $\F$ of norm at most $2$ sending $u$ to $v$.
\end{lemma}
\begin{proof}
For $z\in c_0$ put
$d_z(r)=(\sum_i w_i(|z_i|-r)_+^2)^{1/2}$, allowing infinity at
zero. Clipping each entry to $[-r,r]$ minimizes the $H$-norm of
the discrepancy at supremum budget $r$, so
\[
 K_{\F}(t,z)=\inf_{r\ge0}(r+t d_z(r)).
\]
The triangle inequality and convexity of positive parts give
convexity of $d_z$. If $r>0$ and $d_v(r)>0$ then only finitely
many coordinates can be active locally. The supporting slope
$g=-\sum_i w_i(|v_i|-r)_+/d_v(r)$ is strictly negative; the
supporting inequality extends to zero by monotone convergence.
Thus for $t=-1/g$,
$r+t d_v(r)=K_{\F}(t,v)\le K_{\F}(t,u)\le r+t d_u(r)$.
We get $d_v\le d_u$ also at zeros of $d_v$, and by limits at $0$.
For $s=r^2\ge0$ this gives
\[
 \sum_i w_i(|v_i|^2-s)_+
 \le 4d_v(r/2)^2\le 4d_u(r/2)^2
 \le\sum_i w_i(4|u_i|^2-s)_+ ,
\]
using $(a^2-r^2)_+\le4(a-r/2)_+^2\le(4a^2-r^2)_+$ for $a\ge0$.

Put $y_j=|v_j|^2$ and $x_i=4|u_i|^2$. We claim there exists
a nonnegative matrix $B$ with
\begin{equation}\label{eq:matrix}
 \sum_i B_{ji}x_i=y_j,\qquad
 \sum_i B_{ji}\le1,\qquad
 \sum_j w_j B_{ji}\le w_i .
\end{equation}
For $j\le N$ repeat $y_j$ exactly $w_j$ times to form a list
$Y'$ of length $h=\sum_{j\le N}w_j$. From the list with $w_i$
copies of each $x_i$ take the $h$ largest entries to form $X'$.
They exist since $x_i\to0$, using zero copies as needed.
For $k\le h$ let $s$ be the $k$th largest entry of $X'$.
The sum of the $k$ largest entries of $Y'$ is at most
\[
 ks+\sum_{j\le N}w_j(y_j-s)_+
 \le ks+\sum_i w_i(x_i-s)_+
 =\sum_{i=1}^k (X')_i^\downarrow .
\]
If $s=0$, fewer than $k$ input copies are positive, so the
identity still holds.

Consequently $Y'$ is in the convex hull of signed permutations
of $X'$. Indeed the support function of that hull at $z$ is
$\sum |z|_i^\downarrow (X')_i^\downarrow$ by rearrangement,
which by summation by parts dominates
$\sum |z|_i^\downarrow (Y')_i^\downarrow\ge z\cdot Y'$.
Apply finite-dimensional separation. The corresponding average
of signed permutation matrices sends $X'$ to $Y'$ with absolute
row and column sums at most one. Take entrywise absolute values
and scale each row down to give equality again, using zero rows
for zero targets. Average the $w_j$ output rows for each $j$
and sum coefficients within each input group. The resulting
matrix satisfies \eqref{eq:matrix} for the first $N$ outputs:
the weighted column sum is bounded by the number of selected
copies of $i$. Set other rows to zero and pass to an entrywise
convergent subsequence. The bounds pass by finite partial sums;
the equalities pass since tails are at most $\sup_{i>k}x_i$.

For $v_j\ne0$ take $T_{ji}=4B_{ji}u_i/v_j$, and otherwise
take the zero row. Then $Tu=v$ and by Cauchy--Schwarz and
\eqref{eq:matrix},
\[
 |(Tz)_j|^2\le4\sum_i B_{ji}|z_i|^2 .
\]
Thus $T$ is bounded by two on $\el$ and on $H$. It maps $c_0$
into $c_0$ since finite sequences are dense there and are
sent into $H\subset c_0$.
\end{proof}

\section{A Hilbert endpoint and an extendible profile read}
Write $G=\ell^2(M)$ with unit vectors $f_m$ and put
\[
 R=c_0(\N;G),\qquad
 A_1=\{d:\|d\|_{A_1}^2=\sum_n 4^n\|d_n\|_G^2<\infty\}.
\]
Thus $A_1$ is a separable Hilbert space contractively and densely
included in $R$, which has the supremum norm. Write $d_{nm}$
for the $m$th coordinate of $d_n$.

For a sequence $a=(a_m)_{m\in M}$ of columns in $X$ use
\[
 \|a\|_*=\sup_n\Big(\sum_m|a_m(n)|^2\Big)^{1/2}.
\]
Use only the completion of finite column arrays in this norm:
equivalently $\|a\|_*<\infty$ with
$\|(a_m)_{m\ge k}\|_*\to0$. Indeed a limit in $\ell^\infty(\N;G)$
has columns in $X$ and uniform tails, and these conditions
suffice by truncation. Let $D$ consist of such $a$ paired with
$b\in c_0(M;X)$, subject to
\[
 a_m-m b_m\in j(c_0)\quad(m\in M),\qquad
 d(a):=\sum_m\dist_X(a_m,j(c_0))<\infty .
\]
Set
\[
 \|(a,b)\|_D=\max(\|a\|_*,\|b\|_\infty,d(a)),\qquad A_0=Z(D,R).
\]
Here $D$ is Banach: adjoining the sequence of quotient classes
$([a_m])_m$ in $\ell^1(M;X/j(c_0))$ gives a closed subspace
of the product with the two array spaces, by coordinate
continuity and the closed constraints. We identify $R$ with
the isometric subspace $a_m=(d_{nm})_n$, $b=0$. The columns
are null and the Hilbert tails uniform because $\|d_n\|_G\to0$
and only finitely many early rows need separate approximation.
Thus $A=(A_0,A_1)$ is nested, with $\cl{A_1}^{\,A_0}=R$.

\begin{lemma}\label{lem:profile}
For $d\in R$ set $u_n=\|d_n\|_G$. Then $K_A(t,d)=K_\F(t,u)$.
The regularized couple $(R,A_1)$ is uniformly CM with bound $2$.
For any such $d$ there is a contraction $Y\to A_0$ taking $u$
to $d$ and mapping the base $H$ contractively to $A_1$.
\end{lemma}
\begin{proof}
Every decomposition of $d$ stays in $R$. Write $d_n=u_n v_n$
with $\|v_n\|_G=1$, taking $v_n=f_0$ at zeros. The read
$z\mapsto(\langle z_n,v_n\rangle)_n$ and the radial lift
$s\mapsto(s_n v_n)_n$ are contractions on the respective
couples $(R,A_1)$ and $\F$ in opposite directions, giving
equality of the $K$-functionals. Read an input, use
Lemma~\ref{lem:transport}, and lift to the output to obtain
the uniform bound on the regularization. The radial lift
extends from $c_0$ to $Y$ by Lemma~\ref{lem:relabel} with
$\lambda=1$.
\end{proof}

The norming read in this proof was only defined on $R$.
Extending it unchanged would be too much to require.

\begin{lemma}\label{lem:read}
For every $d\in R$ there exists a bounded map $A_0\to Y$
taking $d$ to its scalar profile $u$ in the base, mapping
$R$ boundedly into $c_0$ and $A_1$ boundedly into $H$.
For a fixed column $m$, the map $z\mapsto(z_{nm})_n$ on $R$
has an extension of norm at most $m+1$ and weighted norm
at most one.
\end{lemma}
\begin{proof}
For a fixed column take $j^{-1}(a_m-m b_m)$ on $D$.
It has norm at most $m+1$, with norm at most one on $R$,
so apply Lemma~\ref{lem:relabel} with $\lambda=1$. The
weighted assertion follows on $A_1\subset R$.

For the general read we seek bounded vectors $w_n\in G$ with
$\langle v_n,w_n\rangle=1$. We will extend
$H_w z=(\langle z_n,w_n\rangle)_n$, which already has both
bounds on the regularized couple, each at most $\sup_n\|w_n\|_G$.

If some $m_0$ and $\delta>0$ give
$B=\{n:|v_n^{m_0}|\ge\delta\}\in\pp$ (superscripts denote
coordinates), set $w_n=f_{m_0}/v_n^{m_0}$ on $B$, and
$w_n=v_n$ elsewhere. The part on $B$ extends on $D$ into
the base by taking $j^{-1}(a_{m_0}-m_0 b_{m_0})$ divided
coordinatewise by $v_n^{m_0}$ on $B$, zero elsewhere.
Its norm is at most $(1+m_0)/\delta$. Let $r_n$ be the
remaining weights, zero on $B$.

Otherwise every fixed coordinate of $v_n$ tends to zero along
$\pp$. Let $k(n)$ be the first $m$ with
$\sum_{l\le m}|v_n^l|^2\ge1/2$. Take
\[
 r_n=w_n=\frac{P_{\ge k(n)}v_n}{\|P_{\ge k(n)}v_n\|_G^2}
\]
using the tail projection on $G$. The denominator is at least
$1/2$ because the crossing coordinate is retained. Hence
$\|w_n\|_G\le\sqrt2$ and $\langle v_n,w_n\rangle=1$.
For fixed $m$ the set $\{n:k(n)\le m\}$ is small, by the
finite sum of vanishing coordinates.

In either case every column of $r$ has small support.
Put $L=\max(1,\sup_n\|r_n\|_G)$ and
$V_m h=(r_n^m h_n/L)_n$ on $c_0$. These are labels for $Y$.
Extend the remaining read to $D$ by
\begin{equation}\label{eq:series}
 L\sum_{m:V_m\ne0} i_{V_m}(a_m).
\end{equation}
To justify convergence write $a_m=jh_m+g_m$ with
$\|g_m\|\le2\dist_X(a_m,j(c_0))$, taking $g_m=0$ at
distance zero. The errors in \eqref{eq:series} sum absolutely
with bound $2L d(a)$. The array $h$ has uniform Hilbert tails:
its tail norm is at most the corresponding tail norm of $a$
plus $\sum_{m\ge k}\|g_m\|$. The base series therefore
converges uniformly by rowwise Cauchy--Schwarz, to a member
of $c_0$ of norm at most $L(\|a\|_*+2d(a))$. The original
series is linear and bounded; the auxiliary choices need
not be linear. On $R$ this is precisely the remaining read.
Adding the exceptional part when present gives a bounded map
$D\to Y$ extending $H_w$. Apply Lemma~\ref{lem:relabel}
with $\lambda\ge\max(1,\|H_w:R\to c_0\|)$.
\end{proof}

\section{Exact costs and the distinction from a scalar target}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
\emph{Pointwise solvability.}
If $x\notin R$, take a functional on $A_0/R$ equal to one
at $[x]$ and multiply it by any desired output. This bounded
operator on $A_0$ vanishes on $A_1$. If $x\in R$ and
$y\preceq_A x$, then $y\in R$ because
$\lim_{t\downarrow0}K_A(t,z)=\dist_{A_0}(z,R)$: the distance
is a lower bound, and one can first fix an approximation in
$A_1$ and then send $t$ to zero. By Lemma~\ref{lem:profile}
the scalar profiles satisfy the same domination in $\F$.
Use Lemma~\ref{lem:read} on $x$, followed by a scalar transport
from Lemma~\ref{lem:transport} extended to $Y\to Y$ by
Lemma~\ref{lem:relabel} with $\lambda=2$, then the extended
radial lift for $y$. On $A_1$ the intermediate values are in
the base $H$, so this composition is a couple operator.

\emph{A common output.}
Let $P_m:c_0\to R$ insert in column $m$, and set
\[
 h_n=2^{-n/2}\one_E(n),\qquad x^{(m)}=P_m h .
\]
All profiles equal $h$. By the fixed read of column $m$ and
the extension of $P_0$ to $Y$ by relabeling, the cost is at
most $m+1$. For $m=0$ the identity realizes the minimum one.
For $m\ge1$ define $J_m:X\to D\subset A_0$ by
$a_m=g$, $b_m=g/m$ at $g\in X$, with other columns zero.
This is an isometry since $d(a)\le\|g\|$; its nonzero values
are outside $R$. This also proves the assertions on
nonseparability and proper inclusion.

Suppose a couple operator of norm $b$ realizes
$x^{(m)}\mapsto x^{(0)}$. Follow it by the extended column-zero
read to obtain $T:A_0\to Y$ with $T x^{(m)}=h$, of norm at
most $b$ both on $A_0\to Y$ and $A_1\to H$. Write
$D_{ni}=(\rho TP_m e_i)_n$. Since each unit has endpoint
norms $1$ and $2^i$, we have
\begin{equation}\label{eq:sparse}
 |D_{ni}|\le b\min(1,2^{i-n}),\qquad
 |1-D_{nn}|\le b\sum_{i\in E,\ i\ne n}2^{-|i-n|/2}
 \quad(n\in E).
\end{equation}
Indeed the column expansion converges in $A_0$; evaluate it
at $n$ and divide by $h_n$. For $n=k^2$ the latter sum is at
most $2\sum_{j\ge 2k-1}2^{-j/2}$, tending to zero.
Thus $D_{nn}\to1$ along $\pp$, whereas
$(\rho T J_m j e_n)_n\to0$ along $\pp$ by
Proposition~\ref{prop:pz}. Now
\begin{equation}\label{eq:unit}
 \|(m+1)P_m e_n-m J_m j e_n\|_{A_0}=1 ,
\end{equation}
since the only column pair is $(j e_n,-j e_n)$ and its
quotient term vanishes. Apply $\rho T$, evaluate at $n$, and
take the ultrafilter limit. This gives $m+1\le b$, as required.
The regularized assertion was proved in Lemma~\ref{lem:profile}.
\end{proof}

\begin{proposition}\label{prop:scalar}
For $F=(c_0,\ell^\infty(2^n))$, whose second norm is
$\sup_n 2^n|s_n|$, we have $K_F(t,h)\le K_A(t,x^{(0)})$
for every $t>0$. Yet no bounded couple map $A\to F$ sends
$x^{(0)}$ to $h$.
\end{proposition}
\begin{proof}
The inclusion of $H$ into $F_1$ is contractive, so the
comparison follows from Lemma~\ref{lem:profile}. If such a map
$T$ existed, $D=TP_0:c_0\to c_0$ would satisfy
\eqref{eq:sparse} with $b=\|T\|$, by the same endpoint argument.
Pave $D$ at $1/4$. At each length, $\pp$ picks one prefix
cone of square indices, since those cones partition $E$ up to
a finite set. These choices are nested. Except for the single
resulting branch, every branch is eventually in a small cone.
Thus, by countable pigeonholing, there is a small set $C$,
the intersection of such a cone with a paving color, meeting
uncountably many members of $\A$ infinitely often.
For the label $V=P_0P_C$ of $A_0$, $T i_V:X\to c_0$
agrees on $j(c_0)$ with $D P_C$. As in the proof of
Proposition~\ref{prop:pz}, for all but countably many
$A'\in\A$,
\[
 T i_V\one_{A'}=D^\row\one_{A'\cap C}.
\]
Choose such an $A'$ with infinite intersection. On its
intersection with $C$ the right side has modulus at least
$1/2$ eventually, by paving and $D_{nn}\to1$ on $E$.
This contradicts nullity.
\end{proof}

In particular the example does not have the pointwise
property into the fixed target of \cite{UO}. Neither a
regular counterexample nor one with separable first
endpoint or a Banach lattice realization is asserted.
The linked Lean proofs cover local implications under
explicit hypotheses. The finite checks test models of steps
in the argument. Neither replaces the infinite-dimensional
or set-theoretic proofs above.

\paragraph{Provenance and reproducibility.}
OpenAI language models developed the arguments, assisted with literature searches and drafted the text. Separate AI reviews checked the mathematics. This preprint has not undergone human peer review.
The \href{https://github.com/JA20261201/MATH/tree/6413d78b57686aeaa1c2fbdda1dffbc9e7e263bb/publications/2027-01-04/groups/OrbitCounterexample}{versioned verification package}
contains local Lean proofs with explicit inputs and finite Python checks, not a formalization of the entire manuscript. The mathematical text is unchanged from the source in that package.

\end{document}